\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.08in,headheight=14pt,headsep=15pt,footskip=27pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,microtype,xcolor,fancyhdr,hyperref}
\definecolor{ink}{HTML}{153D53}
\hypersetup{colorlinks=true,citecolor=ink,linkcolor=ink,urlcolor=ink,
 pdfauthor={Sayed Barez},bookmarksnumbered=true,
 pdftitle={Tensor semistability and asymptotic slice rank over arbitrary fields}}
\newtheorem{thm}{Theorem}

\newtheorem{lem}{Lemma}[section]
\newtheorem{prop}[lem]{Proposition}
\newcommand{\bx}{\boxtimes}
\newcommand{\tp}{\otimes}
\newcommand{\bK}{\overline K}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\eps}{\varepsilon}
\newcommand{\zgeo}{\zeta_{\rm geom}}
\newcommand{\kk}{\Bbbk}
\allowdisplaybreaks
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Tensor semistability and asymptotic\\[3pt]
slice rank over arbitrary fields\par}
\vspace{9pt}
{\large Sayed Barez\par}
\vspace{4pt}
December 11, 2026
\end{center}
\begin{abstract}
We prove that Kronecker products preserve geometric semistability under the full special linear groups of the grouped tensor factors, in every characteristic. This answers a question of Sawin. In positive characteristic we reuse one Steinberg module to obtain nonvanishing determinant contractions of arbitrarily large tensor powers with only a bounded number of exceptional positions. We use the product theorem to compute weighted asymptotic slice rank over every field. The limit exists, is invariant under field extension, and determines Strassen's upper support functionals computed over the algebraic closure. These functionals are spectral points, proving the conjecture of Christandl, Lysikov and Zuiddam. We also prove Derksen's weighted product inequality for $G$-stable rank over perfect fields. Over a perfect field the support minimum can be taken in ground-field bases. Over every imperfect field we construct a three-tensor for which the ground-field support functional is strictly submultiplicative on its square at every strictly positive weight.
\end{abstract}

\section{Introduction}\label{intro}

When we group corresponding factors of two tensors, we enlarge the group of changes of basis. Even if $T$ and $S$ are semistable, a change of basis on a grouped factor can mix the two spaces in ways that separate basis changes cannot. Sawin \cite{sawin} asked whether such mixing can make the product unstable. We show that semistability survives the larger group. The same argument will let us control the supports of tensor powers in bases adapted to arbitrary slice decompositions.

\subsection{The product theorem}
Let $K$ be a field with algebraic closure $\bK$, and let $h\ge2$. All spaces are finite dimensional. For
$T\in\bigotimes_{i=1}^h V_i$ and $S\in\bigotimes_{i=1}^h Y_i$,
write $T\bx S$ for the image of $T\tp S$ under the canonical regrouping
\[
  \left(\bigotimes_{i=1}^h V_i\right)\tp
  \left(\bigotimes_{i=1}^h Y_i\right)
  \ \simeq\ \bigotimes_{i=1}^h (V_i\tp Y_i).
\]
We call the $h$ factors the legs. A further coefficient space $C$ may be appended to $T$ on which the group acts trivially. We call this space passive. With passive space $C'$ for $S$, the product has passive space $C\tp C'$. Taking $C=K$ recovers the usual convention. A tensor is \emph{geometrically semistable} if, after extension to $\bK$, the Zariski closure of its orbit under $\prod_i\SL(V_i)$ omits zero. Throughout the paper semistability has this geometric meaning.

\begin{thm}[Semistability under products]\label{prod}
If $T$ and $S$ are semistable, then $T\bx S$ is semistable under
$\prod_i\SL(V_i\tp Y_i)$. The dimensions of corresponding legs may differ, and both tensors may have passive coefficient spaces.
\end{thm}

The three-leg case answers Sawin's question. The passive spaces are useful even when the tensor of interest has none. In Section~\ref{sec:blocks} they allow us to turn a prescribed nonuniform marginal into a uniform one by repeating coordinates.

\subsection{Slice rank and support functionals}
Omit passive spaces from the remaining statements. All logarithms are natural. Write $\Delta=\{\theta\in\mathbb R_{\ge0}^h:\sum_i\theta_i=1\}$ and $H(p)=-\sum_j p_j\log p_j$, with $0\log0=0$. A product basis $B$ determines a support $\supp_B T$, the set of index tuples with nonzero coefficient. Write $P_i$ for the $i$th marginal of a probability distribution $P$ on that support. For $T\ne0$ and $\theta\in\mathbb R_{\ge0}^h$, set
\begin{equation}\label{defrho}
 \rho_\theta(T)=\min_{B\ {\rm over}\ \bK}
 \ \max_{P\ {\rm on}\ \supp_B T}
       \sum_i\theta_i H(P_i),\qquad
 \zgeo^\theta(T)=\exp\rho_\theta(T).
\end{equation}
There are only finitely many possible support patterns for a fixed format. The minimum is attained, and the maximum is attained by compactness. For $\theta\in\Delta$, $\zgeo^\theta$ is Strassen's upper support functional \cite{str} after extension to $\bK$. We denote by $\zeta_K^\theta$ the same expression with the minimum taken over $K$-bases. We set both exponentiated functionals to zero on the zero tensor.

For $\xi\ge 0$ with $\max_i\xi_i=1$, write $S_{\xi,K}(T)$ for the minimum of $\sum_{\xi_i>0} r_i^{1/\xi_i}$ over subspaces $U_i\subseteq V_i$ over $K$, where $\dim U_i=r_i$, $r_i=0$ if $\xi_i=0$, and
\begin{equation}\label{cover}
 T\in\sum_i V_1\tp\cdots\tp U_i\tp\cdots\tp V_h .
\end{equation}
This is the weighted slice rank of \cite{clz}. Taking all $\xi_i=1$ gives ordinary slice rank.
Put $\Xi=\{\xi\in\mathbb R_{\ge0}^h:\max_i\xi_i=1\}$. We call a leg active for the slice cost if $\xi_i>0$.

\begin{thm}[Weighted slice rates and spectral points]\label{main}
For every field $K$, every nonzero tensor $T$ over $K$ and every $\xi\in\Xi$, the limit
\[
 G_{\xi,K}(T)=\lim_{N\to\infty}S_{\xi,K}(T^{\bx N})^{1/N}
\]
exists and is unchanged by any extension of $K$. It satisfies
\begin{equation}\label{rate}
 \log G_{\xi,K}(T)=\min_{\lambda\ge0,\ \lambda\cdot\xi=1}\rho_\lambda(T).
\end{equation}
Conversely, for every $\theta\in\Delta$,
\begin{equation}\label{inverse}
 F^K_\theta(T):=\max_{\xi\in\Xi}
 G_{\xi,K}(T)^{\theta\cdot\xi}=\zgeo^\theta(T).
\end{equation}
With value zero at zero, $F^K_\theta$ is a spectral point. It is additive on direct sums, multiplicative on Kronecker products, monotone under local linear maps and equal to $n$ on $\sum_{j=1}^n e_j^{\tp h}$.
\end{thm}

In particular, for ordinary slice rank $\mathrm{SR}$, the constraint in \eqref{rate} is exactly $\lambda\in\Delta$. Thus
\[
 \lim_{N\to\infty}\mathrm{SR}_K(T^{\bx N})^{1/N}
       =\min_{\theta\in\Delta}\zgeo^\theta(T).
\]
The cover on the left must be defined over $K$. The minimization on the right can use bases defined over $\bK$.

\subsection{The role of the ground field}
For a positive cost vector $\alpha$ write $g_\alpha$ for Derksen's $G$-stable rank over a perfect field. We recall its filtration formula in Section~\ref{sec:stable}.

\begin{thm}[Descent and stable rank]\label{field}
For every tensor $T$ over $K$ there is a constant $D_T\ge1$ such that, for all $\theta\in\Delta$ and $N\ge1$,
\begin{equation}\label{bounded}
 (\zgeo^\theta(T))^N \ \le\ \zeta_K^\theta(T^{\bx N})
 \ \le\ D_T(\zgeo^\theta(T))^N .
\end{equation}
In particular, $\lim_{N\to\infty}\zeta_K^\theta(T^{\bx N})^{1/N}=\zgeo^\theta(T)$.

If $K$ is perfect, one can take $D_T=1$. Over every perfect field and for all positive real cost vectors $\alpha,\beta$,
\begin{equation}\label{derksen}
 g_{\alpha\beta}(T\bx S)\ \ge\ g_\alpha(T)g_\beta(S),
 \qquad (\alpha\beta)_i=\alpha_i\beta_i .
\end{equation}
If $K$ is imperfect, there is a three-tensor $T$ over $K$ such that
$\zeta_K^\theta(T\bx T)<\zeta_K^\theta(T)^2$ for every strictly positive $\theta\in\Delta$. For this tensor the filtration minimum over $K$-bases also fails to be supermultiplicative at unit costs.
\end{thm}

\subsection{Relation to previous work}
Christandl, Lysikov and Zuiddam \cite{clz} introduced the weighted slice ranks and related them to the quantum functionals over $\mathbb C$. For three legs Theorem~\ref{main} proves their conjecture that the functions $F^K_\theta$ are additive and multiplicative over every field \cite[Conjecture 9, restated as Conjecture 54]{clz}. Sakabe, Do\u{g}an and Walter \cite[Theorems I.1 and I.5]{sdw} identified the complex upper support functionals with the quantum functionals and gave the corresponding slice-rank formula. Alman, Li and Pratt \cite[Theorem 1.1]{alp} proved that the upper support functionals on the edges of the three-leg simplex are spectral points over every field. Our example over imperfect fields concerns the interior of that simplex.

Derksen proved \eqref{derksen} over $\mathbb C$ and conjectured it for perfect fields of positive characteristic \cite[Section 1.3 and Theorem 5.4]{der}. Theorem~\ref{field} proves that extension. It also supplies the hypothesis in the spectral minimization result of Alman, Li and Pratt \cite[Corollary 3.15]{alp}. Formula~\eqref{rate} specifies the family of spectral points that suffices for ordinary slice rank. No identification of asymptotic slice rank with asymptotic subrank is used.

\subsection{Outline of the proof}
In positive characteristic an invariant polynomial need not lift to an invariant multilinear form of the same degree. Section~\ref{sec:det} instead lifts its action on one fixed auxiliary module. Iterating the lift uses only two copies of the auxiliary data, one at each end. Consequently the number of positions outside full determinant blocks stays bounded as the tensor power grows.

In Section~\ref{sec:orbit}, instability of a product would give a cover by permutation-invariant subspaces of exponentially small relative dimension. A nonvanishing determinant contraction forces one of those subspaces to have relative dimension at least an inverse polynomial. This proves Theorem~\ref{prod}.

Sections~\ref{sec:blocks} and~\ref{sec:var} use the product theorem to realize prescribed marginals in bases adapted to arbitrary additional flags. This is the common step in the entropy and stable-rank arguments. Sections~\ref{sec:ent} and~\ref{sec:slice} prove Theorem~\ref{main}. Sections~\ref{sec:stable} and~\ref{sec:descent} prove Theorem~\ref{field}.

\section{Determinant contractions with bounded exceptional sets}\label{sec:det}
Work over an algebraically closed field $\kk$. Put $n_i=\dim V_i>0$, $W=(\bigotimes_i V_i)\tp C$ and $G=\prod_i\SL(V_i)$. A block determinant on $n_i$ vector positions means evaluation of a fixed nonzero volume form in a specified order.

\begin{lem}[Bounded exceptional positions]\label{witness}
If $T\in W$ is semistable, there are $d>0$ and constants $c_i$ such that for every positive multiple $N$ of $d$ there are forms $L_i$ on $V_i^{\tp N}$ and $L_0$ on $C^{\tp N}$ with
\[
  (L_1\tp\cdots\tp L_h\tp L_0)(T^{\bx N})\ne0.
\]
Each $L_i$, $i>0$, is a product on disjoint slots of block determinants and a form on at most $c_i$ remaining slots.
\end{lem}

\begin{proof}
The product of the special linear groups is reductive. By the invariant criterion for reductive groups \cite{hab,mfk}, choose a homogeneous invariant $f$ of degree $d>0$ nonzero at $T$. Let $E=W^{\tp d}$, $D=E^{\mathfrak S_d}$ and $Q=E/D$. Duality identifies $D^*$ with the coinvariants of $(W^*)^{\tp d}$, hence with $\Sym^d(W^*)$. Thus $f$ gives a $G$-map $D\to\kk$ taking $x^{\tp d}$ to $f(x)$. This step uses no polarization denominators.

\paragraph{Lifting the invariant.}
We claim there is a fixed nonzero finite-dimensional $G$-module $A$ and an equivariant extension
\[
 \Phi:E\tp A\longrightarrow A,\qquad
 \Phi|_{D\tp A}=f\tp{\rm id}_A.
\]
In characteristic zero use $A=\kk$ and complete reducibility. In characteristic $p>0$, let $A$ be the external tensor product of the Steinberg modules of highest weights $(p^r-1)\rho_i$, with $\rho_i$ the half sum of positive roots. Trivial factors use $\kk$. Write $\lambda$ for this tuple of highest weights. Choose $r$ so large that $\lambda+\nu$ is dominant for every weight $\nu$ of $Q^*$. This is possible since $Q^*$ has finitely many weights and every nontrivial component of $\lambda$ pairs with each of its simple coroots as $p^r-1$.

We give the details in positive characteristic. For the product of the negative Borels $B\subset G$, the Steinberg module
$A=\operatorname{ind}_B^G\kk_\lambda$ is simple and self-dual, and it is also the Weyl module of highest weight $\lambda$ \cite[Part II, Sections 2--4]{jan}. The tensor identity gives
\[
 Q^*\tp A \simeq \operatorname{ind}_B^G(Q^*|_B\tp\kk_\lambda).
\]
The restriction $Q^*|_B$ has a filtration by characters because $B$ is connected and solvable. After twisting, the characters have weights $\lambda+\nu$, all dominant. For each of these characters the higher derived induction functors vanish by Kempf vanishing. Induction along the filtration, using the long exact sequences, gives $Q^*\tp A$ a filtration by induced modules. This is the large Steinberg twist of \cite[proof of Lemma 4.2]{svk}. The same argument applies to our product group, since its flag variety is a product and its induced modules are external tensor products.

Weyl--induced Ext vanishing \cite[Part II, Section 4]{jan}, applied to the successive quotients, now gives
$\Ext^1_G(A,Q^*\tp A)=0$. Dualize $0\to D\to E\to Q\to0$ and tensor with $A$ to obtain
\[
 0\longrightarrow Q^*\tp A\longrightarrow E^*\tp A
 \longrightarrow D^*\tp A\longrightarrow0.
\]
The vanishing lifts the equivariant map $A\to D^*\tp A$, $a\mapsto f\tp a$, to a map $A\to E^*\tp A$. Evaluating on $E$ gives the required $\Phi$.

\paragraph{Iteration.}
For $N=md$ compose $\Phi$ successively on $m$ blocks, passing the same auxiliary factor from one step to the next. The resulting equivariant map sends $T^{\tp N}\tp a$ to $f(T)^m a$. Evaluation against $\phi\in A^*$ with $\phi(a)=1$ produces a nonzero value of an invariant form on $W^{\tp N}\tp A\tp A^*$. Using a matrix coefficient avoids any issue with the trace of the identity in characteristic $p$. More explicitly, if $\Phi_m:E^{\tp m}\tp A\to A$ denotes the composition, the invariant form is
\[
   (v,a,\phi)\longmapsto \phi\bigl(\Phi_m(v\tp a)\bigr).
\]
Only the first and last auxiliary factors remain, independently of $m$.

\paragraph{Determinants.}
Both $A$ and $A^*$ are quotients of $\bigotimes_i V_i^{\tp a_i}$ for fixed $a_i$. In positive characteristic take $a_i=(p^r-1)n_i(n_i-1)/2$. Indeed the fundamental induced modules for $\SL_n$ are exterior powers of the defining module. Multiply $p^r-1$ copies of each fundamental module as sections on the flag variety. The product of nonzero sections is nonzero by irreducibility, so the map onto the simple Steinberg module is surjective. Precompose with the exterior quotient maps and use self-duality. In characteristic zero take $a_i=0$.

Pull back the form through the two surjections. Pure auxiliary inputs span, so choose such inputs retaining nonvanishing. Before fixing their values, the characteristic-free first fundamental theorem for special linear groups on vectors \cite{dcp} expresses the invariant as a sum of products of determinants on each leg times arbitrary forms on the passive slots. Indeed independent groups here act on separate factors, and multidegree one in every vector forces a partition into determinant blocks. One summand has nonzero value. On fixing the auxiliary inputs there are at most $2a_i$ affected determinants in leg $i$, each involving at most $n_i-1$ original positions. Thus $c_i=2a_i(n_i-1)$ suffices.
\end{proof}

\section{Instability versus permutation orbits}\label{sec:orbit}
A weighted filtration is a descending flag split by a basis with real weights. Its space at $t$ is spanned by basis vectors with weight at least $t$. On tensor products add weights, giving passive spaces weight zero. For a tensor $X$ write $\nu_F(X)$ for the minimum total weight of a nonzero coefficient in adapted bases. The condition $\nu_F(X)\ge b$ is intrinsic, since it means membership in the sum of tensor products of flag spaces at levels with sum at least $b$. Write $\tr F$ for the sum of weights, counted with multiplicities. Two filtrations on one space have a common splitting basis. One obtains it by successively lifting bases of the quotients of pairwise intersections by the sum of the two next smaller intersections.

\begin{lem}[Dimension of a permutation span]\label{orbit}
Let $V$ have dimension $n$, $N=nt+s$, and $L$ be a product of $t$ block determinants and a form on $s$ slots. If $L$ is nonzero on an $\mathfrak S_N$-invariant subspace $U\subseteq V^{\tp N}$, then
\[
 \dim U\ \ge\ (nt)!\prod_{j=0}^{n-1}\frac{j!}{(t+j)!}
 \ \ge\ \frac{n^{N-s}}{(N+n)^{n+n(n-1)/2}} .
\]
More generally, suppose $U\subseteq V^{\tp N}\tp Y^{\tp N}$ is invariant under $\mathfrak S_N\times\mathfrak S_N$, acting separately on the two sets of positions. If a product $L\tp L'$ of two forms of the indicated kind is nonzero on $U$, then $\dim U$ is at least the product of the two respective bounds.
\end{lem}

\begin{proof}
Apply the unnormalized signed sum of permutations on each full block to a vector of $U$ with nonzero evaluation. In a volume-one basis this operator sends a simple tensor to its determinant times
\[
 z=\sum_{\sigma\in\mathfrak S_n}\operatorname{sgn}(\sigma)
 e_{\sigma(1)}\tp\cdots\tp e_{\sigma(n)}.
\]
The formula holds in characteristic two as well, by multilinearity and cancellation on repeated letters. After reordering, $U$ contains $z^{\tp t}\tp y$ for some nonzero $y$, since contracting $y$ with the residual form gives the original value.

For each standard tableau of a rectangle with $n$ rows and $t$ columns distribute the $t$ copies of $z$ along its columns. The least word in lexicographic order records the row of each entry and has coefficient one. Different standard tableaux have different such words, since the row entries increase. The resulting vectors are independent. The hook formula \cite{frt} gives the first inequality. The largest multinomial coefficient of order $nt$ in $n$ letters is $(nt)!/(t!)^n\ge n^{nt}/(nt+1)^n$. Bounding $(t+j)!/t!$ by $(N+n)^j$ gives the second inequality. For two families apply the signed sums independently. The joint residual vector can be entangled, but the two residual forms show it is nonzero. The two independent families of tableau vectors give their tensor product family.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{prod}]
Set $R=T\bx S$, $Z_i=V_i\tp Y_i$ and $b_i=\dim Z_i$. Semistability forces full flattening rank in every active leg. Otherwise positive weights on the occupied subspace and compensating negative weights on its complement destabilize the tensor. The flattenings of $R$ and its powers therefore also have full rank.

Suppose $R$ is unstable. Hilbert--Mumford \cite{mfk,kempf} gives trace-zero weights in each leg with strictly positive sums on the support. Subtract a small common positive constant from each weight, retaining nonnegative sums. The means are now negative. After scaling by a sufficiently small positive factor, the mean exponential in each leg is bounded by a common $q<1$, by differentiating at scale zero. On $R^{\bx N}$ the product bases with added weights give $\nu_F(R^{\bx N})\ge0$ and mean exponentials at most $q^N$.

Among all real filtrations with this last support inequality on $X_i=Z_i^{\tp N}$ minimize
\begin{equation}\label{J}
 J(F)=\sum_i b_i^{-N}\tr \exp(F_i),
 \qquad \tr\exp(F_i)=\sum_j\exp(w_{ij}).
\end{equation}
The minimum exists. In $J\le h$ all weights are at most $B=\log(h\max_i b_i^N)$, and each is at least $-(h-1)B$ since every coordinate occurs by full flattening rank. There are finitely many realized supports. For each choose a realizing basis and minimize on a compact box cut by closed inequalities. The minimizing filtrations are unique. Split two minimizers in common bases and take midpoint weights there. Feasibility follows from linearity of the support inequalities, and strict convexity forces identical weights in that basis.

Any tuple of invertible maps fixing the tensor, even with an accompanying passive transformation, preserves the optimum. Regroup
\[
 X_i=V_i^{\tp N}\tp Y_i^{\tp N}.
\]
The two symmetric groups independently permuting all copies of $T$ and all copies of $S$ fix the full tensor, provided that they also permute the respective passive slots. Thus the spaces $U_i$ of weights at least zero are invariant under both groups. Comparison with the product bases gives
\[
 \dim U_i\le h q^N b_i^N.
\]
Every support entry has a nonnegative weight in at least one leg, so these $U_i$ give a cover as in \eqref{cover}, with the passive factor appended.

Take arbitrarily large $N$ divisible by both degrees in Lemma~\ref{witness}. Tensor the two nonvanishing evaluations from that lemma. Some active product form must be nonzero on its $U_i$, since otherwise it would annihilate the cover. Let $m_i=\dim Y_i$ and let $c_i,c'_i$ be the two bounds for exceptional positions. Put $a(n)=n+n(n-1)/2$. By Lemma~\ref{orbit} the selected leg satisfies
\[
  \frac{\dim U_i}{b_i^N}
  \ \ge\
  \frac{n_i^{-c_i}m_i^{-c'_i}}
  {(N+n_i)^{a(n_i)}(N+m_i)^{a(m_i)}} .
\]
There are finitely many legs. For all sufficiently large $N$ each of these lower bounds exceeds $h q^N$, a contradiction.
\end{proof}

\section{Prescribing marginals in a block decomposition}\label{sec:blocks}
Throughout this section work over an algebraically closed field $\kk$. Write $V_i=\bigoplus_a V_{ia}$ and prescribe a probability vector on each leg giving weight $p_{ia}>0$ to \emph{each coordinate} of block $a$. Thus $\sum_a p_{ia}\dim V_{ia}=1$. Call a tensor \emph{balanced for $p$ in the indicated blocks} if in every choice of bases inside the blocks its support carries a probability distribution with precisely those marginals. With passive coefficients the support consists of active entries having nonzero coefficient vector.

\begin{lem}[Product of prescribed marginals]\label{block}
If two tensors are balanced for $p$ and $q$ in their blocks, their product is balanced in the pair blocks $V_{ia}\tp Y_{ib}$ for per-coordinate probabilities $p_{ia}q_{ib}$.
\end{lem}

\begin{proof}
Separation from the convex hull of marginal vectors of single support points says that failure of balance is equivalent to blockwise weights $w$ in some block bases with
\[
 \nu_w(T)\ge0,\qquad \sum_{i,a}p_{ia}\tr w_{ia}\le -1 .
\]
Indeed shift all weights on one leg by a constant and rescale the strict separation. With one block per leg and uniform marginals, this is exactly instability. Subtracting the means makes the support sums strictly positive, after which one can rationalize trace-zero weights and clear denominators. The converse follows from Hilbert--Mumford.

If failure occurs, the witness minimizing $\sum_{i,a}p_{ia}\tr(w_{ia}^2)$ is unique as a collection of filtrations. The finite-support argument of \eqref{J} applies with a coercive quadratic objective and simultaneous splittings inside each block. Thus any block-preserving symmetry, allowed to act invertibly on the passive factor, preserves this witness.

\paragraph{Uniform marginals by repetition.}
For rational $p$ choose $D$ with $m_{ia}=Dp_{ia}$ integral. Let $\dim M_{ia}=m_{ia}$ and form
\[
 A_i=\bigoplus_a V_{ia}\tp M_{ia},\qquad
 C_{\rm new}=\bigoplus_{\mathbf a}
       C\tp\bigotimes_i M_{i,a_i}^* .
\]
Here $\dim A_i=D$. In the component indexed by $\mathbf a=(a_1,\ldots,a_h)$ place the old component $T_{\mathbf a}$ tensored with the identity tensors of the $M_{i,a_i}$, moving their dual factors to $C_{\rm new}$. Denote the sum by $\widehat T$. Each original supported index in product bases now occurs with every choice of multiplicity indices.

We claim that $\widehat T$ is semistable for the unrestricted active groups exactly when $T$ is balanced in the prescribed blocks. Failure for $T$ lifts by repeating each coordinate weight $m_{ia}$ times on its block. This preserves the support sums and turns the mean weight on $A_i$ into $\sum_a p_{ia}\tr w_{ia}$. Conversely the unique quadratic witness for failure of uniform balance on the enlarged spaces is invariant under every $\GL(M_{ia})$, acting also by the dual action in the passive space. Independent scalar actions separate the blocks. Within a block every invariant subspace is $U\tp M_{ia}$, since the linear span of the invertible matrices over $\kk$ contains the matrix units. Hence each flag step is a direct sum of spaces $U_{ia}\tp M_{ia}$ for subspaces $U_{ia}\subseteq V_{ia}$. Choose block bases adapted to the resulting flags downstairs and use product bases upstairs. Each supported index downstairs has a lift, so feasibility descends. The normalized trace upstairs is exactly the prescribed weighted trace downstairs. We have recovered a witness against balance for $T$.

Enlarging two tensors separately and multiplying gives the enlargement of their product with multiplicity spaces $M_{ia}\tp M'_{ib}$ and denominator $DD'$, up to canonical reordering of the passive summands. Theorem~\ref{prod} proves the rational case. For fixed blocks the allowed probabilities are the intersection of finitely many rational marginal polytopes pulled back by coordinate repetition. Positive real points are limits of positive rational points in the intersection. Apply closedness to the product.
\end{proof}

\section{Balanced initial tensors}\label{sec:var}
For a nonzero tensor we may replace each $V_i$ by the image of the flattening $\bigotimes_{j\ne i}V_j^*\to V_i$. We call the resulting tensor \emph{concise}. Each coordinate then occurs in the support in every basis. For a support minimum this follows by extending bases in one direction and selecting a basis from restricted coordinate functionals in the other, which deletes support entries. For slice covers use projection and inclusion. All spaces in this section are over $\bK$.

For a tuple of weighted flags $w$, the \emph{initial tensor} is the component of total weight $\nu_w(T)$ in the associated graded spaces. In any adapted bases it consists of exactly the coefficients of minimum total weight. A change between splittings can only add terms of higher weight, apart from changing bases within each graded piece.

\begin{lem}[First variation]\label{var}
Let $C(p)$ be a continuous strictly convex function of the tuple of probability marginals, differentiable at positive points. For each basis minimize $C$ over its support marginals and choose a basis maximizing this minimum. Suppose the minimizing marginals $p$ there are positive and $\nabla C(p)$ is constant on each group of equal probabilities within a leg, separating distinct probabilities there. With $w=\nabla C(p)$ the initial tensor is balanced for $p$ in its weight blocks.
\end{lem}

\begin{proof}
First variation gives $\sum_i w_{i,j_i}\ge\langle w,p\rangle$ at every support point. Equality holds on a distribution realizing $p$. All changes of bases inside weight blocks preserve the inequality. Every attainable marginal tuple $r$ after such a change satisfies
\[
 C(r)\ge C(p)+\langle w,r-p\rangle\ge C(p),
\]
with strict first inequality if $r\ne p$. By the outer maximization the new minimum is at most $C(p)$. An attaining distribution therefore has marginals $p$ and lives on the equality component.
\end{proof}

The next lemma permits the testing flag to depend on the whole product. In particular, a slice cover may mix coordinates from different copies of a tensor.

\newpage
\begin{lem}[Compatibility with additional flags]\label{flags}
Suppose each of finitely many tensors has flags whose initial tensor is balanced in its weight blocks for positive marginals $p^{(a)}$. Given any additional flag on each grouped product leg, there are bases adapted to those flags in which the product support admits the marginals $\bigotimes_a p_i^{(a)}$, up to ordering within each leg.
\end{lem}
\begin{proof}
On each product leg use the sum of the original weights multiplied by generic positive scalars $c_a$, the same scalars for all legs. Avoid finitely many hyperplanes so different tuples of blocks on any one leg have different weights. The minimum component is exactly the product of the minimum components, since every $c_a>0$. Its blocks are the separate product blocks. Apply Lemma~\ref{block} repeatedly. Split this filtration and the additional flag in common bases. The induced bases on the graded pieces give a distribution there with the product marginals. Its supported entries are coefficients of minimum total weight in the common bases and therefore belong to the full support. In particular the additional flags may come from subspaces chosen only after forming the product.
\end{proof}

\section{Entropy and spectral identities}\label{sec:ent}
\paragraph{Entropy optimizers.}
For strictly positive $\theta$ take $C(p)=-\sum_i\theta_i H(p_i)$ in Lemma~\ref{var}. All optimal marginals in the chosen basis are positive. If a coordinate were missing, mixing in a supported point using it would increase entropy with infinite right derivative, while losses at positive entries are bounded to first order. Omitting a constant per leg gives weights
\[
 w_{ij}=\theta_i\log p_{ij},\qquad \nu_w(T)=-\rho_\theta(T).
\]
\paragraph{A supporting entropy vector.}
We record a consequence valid for \emph{any} flags with balanced initial tensor and marginals $r$. For any other $\lambda>0$, choose a minimizing basis in \eqref{defrho} for $\lambda$ with maximizing marginals $a$. Its weights $\lambda_i\log a_{ij}$ impose the support lower bound $-\rho_\lambda(T)$ in every adapted basis. Use Lemma~\ref{flags} with these as the additional flags, and average the bound against the distribution obtained there. Nonnegativity of relative entropy gives
\begin{equation}\label{test}
 \rho_\lambda(T)\ge -\sum_{i,j}\lambda_i r_{ij}\log a_{ij}
              \ge\sum_i\lambda_i H(r_i).
\end{equation}
The indexing in the middle expression is that of the common bases. The final inequality extends to nonnegative $\lambda$ by continuity, since the basis minimum is over finitely many patterns.

\paragraph{Products.}
Apply \eqref{test} to the product flags of Lemma~\ref{flags} for two $\theta$-optimizers. Entropy adds on product marginals, giving $\rho_\theta(T\bx S)\ge\rho_\theta(T)+\rho_\theta(S)$. Conversely in product bases each joint marginal has entropy at most the sum of its two component entropies, and projection gives distributions on the two supports. This proves multiplicativity.

\paragraph{Direct sums.}
For direct sums of nonzero tensors take $\theta>0$ with $\sum_i\theta_i=1$, and put $A=e^{\rho_\theta(T)}$, $B=e^{\rho_\theta(S)}$, $t=A/(A+B)$. In the separate optimizing bases every distribution on the sum has weighted entropy at most
\[
 \max_{0\le u\le1}\big\{H(u,1-u)+u\log A+(1-u)\log B\big\}=\log(A+B).
\]
For the reverse bound shift the weights on each leg of the first tensor by $\theta_i\log t$ and on the second by $\theta_i\log(1-t)$. Both minimum total weights now equal $-\log(A+B)$. On the first summand only, add a generic multiple of $(1,\ldots,1,1-h)$ across the legs to avoid every cross-summand weight collision. The initial tensor is a direct sum of the two initial tensors, balanced for $t p_i\oplus(1-t)q_i$ by mixing the two distributions in every block basis. Writing $r_i=t p_i\oplus(1-t)q_i$, we get
\[
 \sum_i\theta_i H(r_i)
 = H(t,1-t)+t\log A+(1-t)\log B
 =\log(A+B).
\]
Equation~\eqref{test} gives the reverse bound. Continuity handles zero entries of $\theta$, since each support pattern contributes a continuous function of the weights. A zero summand is removed by passing to flattening images.

\section{Weighted slice rank over the original field}\label{sec:slice}
Fix $\xi$ as in Theorem~\ref{main} and abbreviate the right side of \eqref{rate} by $g$. The minimum exists since coordinates with $\xi_i=0$ may be set to zero and the remaining feasible simplex is compact.

\paragraph{Upper bound.}
Choose a minimizing $\lambda$ vanishing on inactive legs and a realizing basis. Classify the support words of $T^{\bx N}$ by their joint empirical distributions $P$. There are at most $(N+1)^{|\supp T|}$ types in this basis. For each one,
\[
 \sum_i\lambda_i H(P_i)\le g,\qquad \sum_i\lambda_i\xi_i=1.
\]
Thus some active leg has $H(P_i)\le g\xi_i$. Cover the type by its words on that leg, at most $\exp(NH(P_i))$ by the multinomial bound. This gives a cover of dimensions at most a polynomial times $\exp(Ng\xi_i)$ in each active leg.

The chosen basis is defined over a fixed finite extension $L/K$. In ground-field coordinates expand each covering vector in a $K$-basis of $L$ and span its coefficient vectors over $K$. This increases dimensions by a factor at most $[L:K]$. The enlarged subspaces contain the old ones after scalar extension. The tensor maps to zero in the tensor product of the quotient spaces, since this can be tested after extension. This descends the cover and proves the upper bound without a separability assumption.

\paragraph{Lower bound.}
Fix $\delta>0$. Choose $\eps>0$ small enough that $\eps\sum_i\xi_i<1$ and $\eps\sum_j\log\dim V_j<\delta$. Minimize jointly over bases and $\theta\cdot\xi=1$ under $\theta_i\ge\eps$ on active legs and $\theta_i=\eps$ otherwise. The feasible weight set is compact, and there are finitely many support patterns. For the chosen basis let $p$ be the maximizing marginals. This choice of weights, basis and marginals is independent of $N$. The fixed-basis maximum as a function of positive weights has derivatives $H(p_i)$ by uniqueness of the marginals. Indeed squeeze each difference quotient between the corresponding entropies of maximizers at the two weights and use compactness.

Write $\theta=\eps{\bf1}+(1-\eps\sum_i\xi_i)\lambda$, where $\lambda\cdot\xi=1$ and $\lambda$ vanishes on inactive legs. Varying $\lambda$ toward the vertex $e_i/\xi_i$ shows for every active $i$ that
\begin{equation}\label{entlow}
 \frac{H(p_i)}{\xi_i}\ \ge\ \sum_j\lambda_jH(p_j)
 \ \ge\ g-\eps\sum_j\log\dim V_j .
\end{equation}
Indeed the directional derivative at a minimum in any feasible direction is nonnegative. For the last inequality use
\[
 g\le \rho_\theta(T)
  =\eps\sum_jH(p_j)+(1-\eps\textstyle\sum_i\xi_i)\sum_j\lambda_jH(p_j)
  \le \eps\sum_j\log\dim V_j+\sum_j\lambda_jH(p_j).
\]
Thus $H(p_i)>(g-\delta)\xi_i$ for every active leg.

Take any slice cover of $T^{\bx N}$ over $K$ and extend it to $\bK$. Give each covering subspace weight one and its complement weight zero. Use these additional flags in Lemma~\ref{flags} with $N$ copies of the fixed entropy optimizer. In the common bases every support entry belongs to at least one of the coordinate slices from the cover. Relabel the coordinates on each leg so that the prescribed marginal is precisely $p_i^{\tp N}$. The coordinate subsets $A_i$ corresponding to the covering spaces satisfy $|A_i|=r_i$ and the union bound gives
\[
 1\le\sum_{i:\xi_i>0}p_i^{\tp N}(A_i).
\]
If the cost were at most $e^{N(g-\delta)}$ along an infinite subsequence, then $|A_i|\le e^{N(g-\delta)\xi_i}$. Choose $\eta>0$ smaller than every active gap $H(p_i)-(g-\delta)\xi_i$. Under $p_i^{\tp N}$, the weak law of large numbers applied to the independent variables $-\log p_i(j)$ gives
\[
 p_i^{\tp N}(A_i)
 \le o(1)+|A_i|e^{-N(H(p_i)-\eta)}=o(1).
\]
The exceptional mass here bounds the probability of all words with larger individual probability, so the estimate holds uniformly in the chosen cover. This contradicts the union bound. Since $\delta$ is arbitrary, the lower bound and hence \eqref{rate} follow.

\paragraph{Extension of scalars.}
For any extension $K'/K$, embed $\bK$ into an algebraic closure of $K'$. Realizing a given support pattern is an existential condition consisting of finitely many polynomial equations and inequations over $K$ in the entries of the basis changes. Include nonvanishing of each determinant, and replace any inequation $a\ne0$ by $ab=1$ with a new variable $b$. If the system has a solution in the larger algebraically closed field, its ideal is proper over $\bK$ and the Nullstellensatz gives a solution over $\bK$. Thus the geometric supports are unchanged. Equations~\eqref{defrho} and~\eqref{rate} give the claimed extension invariance.

\paragraph{Inverse formula.}
Write $g_\xi=\log G_{\xi,K}(T)$. Homogeneity gives $(\theta\cdot\xi)g_\xi\le\rho_\theta(T)$, including the zero dot product. For $\theta>0$, let $p$ be its optimizer. Equation~\eqref{test} gives $\rho_\lambda(T)\ge\sum_i\lambda_i H(p_i)$ for every $\lambda\ge0$. If $M=\max_i H(p_i)>0$, put $\xi_i=H(p_i)/M$, so $g_\xi\ge M$ and equality is attained in the desired inverse formula. For boundary $\theta$ take a sequence of positive weights and a convergent subsequence of their entropy vectors. The limiting vector still supports $\rho$ from below by \eqref{test} and attains equality at $\theta$. Use it in the same construction. A zero vector gives $\rho_\theta=0$, when every $\xi$ works.

Local maps carry slice covers to covers of no greater dimensions. Thus \eqref{inverse} implies monotonicity. Additivity and the value one on a nonzero scalar imply normalization on diagonal tensors, proving Theorem~\ref{main}.

\section{The weighted product inequality for stable rank}\label{sec:stable}
For nonzero $T$ the filtration formula of \cite[Theorems 2.4 and 2.5]{der} over perfect $K$ reads
\begin{equation}\label{lp}
 g_\alpha(T)=\min_{B\ {\rm over}\ \bK}
 \min_{w\ge0,\ \nu_w(T)\ge1}\sum_i\alpha_i\tr w_i ,
\end{equation}
where the inner weights are assigned in $B$. Indeed a one-parameter subgroup without poles has nonnegative integral weights in a splitting basis. Its slope is the displayed cost divided by the positive minimum total weight on the support. Dividing by that minimum gives a feasible cover, and clearing denominators reverses this step for rational weights of minimum one. The feasible polyhedron in each basis is rational, so a minimizing vertex can be taken rational even for real costs. Derksen's extension theorem permits the use of $\bK$-bases over a perfect ground field. In the final section we also consider the same minimum restricted to $K$-bases, denoted $g^{\rm flag}_{\alpha,K}$, for arbitrary $K$. This minimum is unchanged on passing to the flattening images. For instance restricting coordinate functionals to those images and choosing bases among them deletes entries, without increasing the cost of the restricted cover. Extension by zero gives the other direction.

For a fixed basis the dual linear program assigns nonnegative mass to support points with every marginal entry bounded by $\alpha_i$ in leg $i$. Divide by the total mass to get
\begin{equation}\label{match}
 \frac{1}{g_\alpha(T)}
   =\max_B\min_{P\ {\rm on}\ \supp_B T}
        \max_{i,j}\frac{P_i(j)}{\alpha_i}.
\end{equation}
To recover this optimization with strict convexity, for integers $\ell\ge2$ put
\[
 C_\ell(p)=\left(\sum_{i,j}(p_{ij}/\alpha_i)^\ell\right)^{1/\ell}
                 -\ell^{-1}\sum_i H(p_i).
\]
These functions converge uniformly to the maximum ratio on the compact domain. They are strictly convex, and mixing in a missing supported coordinate improves the objective by the same infinite derivative argument as before. Within each leg the gradient is strictly increasing in the entry for fixed norm. Lemma~\ref{var} gives balanced initial tensors with marginals $p^{(\ell)}$ for $T$, $q^{(\ell)}$ for $S$ at costs $\alpha,\beta$. Uniform convergence and \eqref{match} imply
\[
 \max_{i,j} p^{(\ell)}_{ij}/\alpha_i\longrightarrow 1/g_\alpha(T)
\]
and likewise for $S$.

Now take any nonnegative cover of $T\bx S$ in \eqref{lp}. Use it as the additional flags of Lemma~\ref{flags}. Its support inequality holds in the common bases, and taking expectations yields
\[
 1\le\Big(\max_{i,j}\frac{p^{(\ell)}_{ij}}{\alpha_i}\Big)
       \Big(\max_{i,k}\frac{q^{(\ell)}_{ik}}{\beta_i}\Big)
       \sum_i\alpha_i\beta_i\tr w_i .
\]
Let $\ell$ tend to infinity and minimize over the cover. This proves \eqref{derksen}. The zero case is immediate.

\section{Ground-field bases and inseparability}\label{sec:descent}

\subsection{A variational formula for the support functional}
Take $\theta_i>0$ with $\sum_i\theta_i=1$ and $T$ concise. Write $\rho_{\theta,K}=\log\zeta_K^\theta$. There is a useful intrinsic formula
\begin{equation}\label{gibbs}
 e^{\rho_{\theta,K}(T)}=
 \min_{F\ {\rm over}\ K,\ \nu_F(T)\ge0}
 \sum_i\theta_i\tr\exp(F_i/\theta_i).
\end{equation}
Indeed, in adapted bases take maximizing marginals $p$. The entropy inequality
\[
 \log\tr\exp(F_i/\theta_i)
 \ge H(p_i)+\sum_j p_{ij}w_{ij}/\theta_i
\]
follows by relative entropy against normalized exponentials. Weight by $\theta_i$, sum, use feasibility and the weighted arithmetic--geometric mean inequality. Equality is attained in a minimizing basis by $w_{ij}=\theta_i(\log p_{ij}+\rho_{\theta,K}(T))$ using first variation. The common splitting and strict convexity argument of \eqref{J} proves uniqueness of the minimizing filtrations.

Over $\bK$ the unique flags are invariant under every automorphism over $K$. For perfect $K$ they descend, as is seen by taking reduced echelon matrices for each step and using that the fixed field is $K$. Hence the ground-field and geometric answers agree. Boundary weights follow by continuity.

\subsection{A uniform bound on the cost of descent}
Choose one basis over $\bK$ realizing each geometric support pattern of $T$. All these bases are defined over a single finite extension $L/K$, since there are finitely many and every entry is algebraic. Set $D_T=[L:K]$. In particular, $L$ does not depend on $\theta$ or $N$.

For $\theta>0$, choose one of these bases attaining the geometric minimum and the corresponding weights from \eqref{gibbs}. On $N$ copies add the weights in the product bases. The support sums remain nonnegative. The exponential trace in each leg is now $e^{N\rho_\theta(T)}$, because the single-copy trace equals $e^{\rho_\theta(T)}$.

For each step $U$ of each resulting flag over $L$, let $U_K$ be the $K$-span of the coefficient vectors obtained by expanding the elements of $U$ in a fixed $K$-basis of $L$. It suffices to expand an $L$-basis of $U$, since multiplication by an element of $L$ acts by a matrix over $K$ on its coefficients. Thus $\dim_K U_K\le D_T\dim_L U$ and $U_K\tp_K L$ contains $U$. This operation preserves inclusions. Use the same levels on the resulting nested spaces, dropping repeated steps. Feasibility descends since the new tensor filtration at zero contains $T^{\bx N}$ after scalar extension.

To see the cost explicitly, let $u_1<\cdots<u_s$ be the levels on leg $i$ and put $E_j=e^{u_j/\theta_i}$, $E_0=0$. Then
\[
 \tr\exp(F_i/\theta_i)=
 \sum_{j=1}^s(E_j-E_{j-1})\dim F_i^{\ge u_j}.
\]
Each coefficient is nonnegative. The descended trace therefore increases by a factor at most $D_T$. Using \eqref{gibbs} and multiplicativity over $\bK$ gives
\[
 (\zgeo^\theta(T))^N
  =\zgeo^\theta(T^{\bx N})
  \le\zeta_K^\theta(T^{\bx N})
  \le D_T(\zgeo^\theta(T))^N .
\]
The constant is uniform in $\theta$, so continuity proves \eqref{bounded} on the closed simplex for each $N$. The $N$th root limit follows. For $T=0$ take $D_T=1$.

\newpage
\subsection{A purely inseparable example}

\begin{prop}[A square over an imperfect field]\label{example}
Let $K$ be imperfect of characteristic $p$, choose $s\in K\setminus K^p$ and put $L=K(t)$ with $t^p=s$. Let $\ell:L\to K$ extract the coefficient of $t^{p-1}$ in the power basis. Let $T\in(L^*)^{\tp 3}$ be the trilinear form $T(x,y,z)=\ell(xyz)$, with $L^*=\operatorname{Hom}_K(L,K)$. For all strictly positive $\theta\in\Delta$ on three legs,
\[
 \zeta_K^\theta(T)=p,\qquad \zeta_K^\theta(T\bx T)<p^2 .
\]
At unit costs $\mathbf 1=(1,1,1)$ we have
\[
 g^{\rm flag}_{\mathbf 1,K}(T)=p,\qquad
 g^{\rm flag}_{\mathbf 1,K}(T\bx T)\le \frac{3p^2}{4}.
\]
\end{prop}

\begin{proof}
The extension has degree $p$. In any bases, fixing any nonzero first input gives a nonsingular $p$ by $p$ matrix, since multiplication by a nonzero element is invertible and $\ell\ne0$. In every first-leg slice take a supported permutation from the determinant expansion. Uniform mass on the $p^2$ chosen entries gives uniform marginals. Thus every marginal has entropy $\log p$, its largest possible value. Scaling this distribution by $p$ gives a dual feasible mass of $p$ at unit costs. Covering a single whole leg has cost $p$, proving the two single-copy equalities.

Identify $L\tp_K L$ with $L[u]/(u^p)$ via the first copy of $L$ and $u=1\tp t-t\tp1$. The presentation follows from $u^p=0$, generation and dimension. Use the basis $t^a u^b$ of the input space and its dual for the tensor coordinates. Here $0\le a,b<p$. A supported triple for the square must have $b_1+b_2+b_3\le p-1$, since the square is the product form with functional $\ell\tp\ell$. In fact equality is necessary, since for lower total degree no second-factor $t^{p-1}$ appears. Uniform marginals on all three legs would have expected sum $3(p-1)/2$. Compactness and strict positivity of $\theta$ imply that the maximum weighted entropy in this basis is strictly less than $2\log p$. Finally assign the weight $(1-b/(p-1))/2$ to each coordinate indexed by $t^a u^b$ on every leg. The support sums equal one, and the total cost is
\[
  3p\sum_{b=0}^{p-1}\frac{1-b/(p-1)}2=\frac{3p^2}{4}.
\]
\end{proof}

This completes the proof of Theorem~\ref{field}. In particular, the choice of geometric bases in \eqref{inverse} matters even for tensors of order three.

\paragraph{The two-dimensional case.}
For example, take $K=\mathbb F_2(s)$ with $s$ transcendental, $p=2$ and $\theta=(1/3,1/3,1/3)$. The functional has value $2$ on the original tensor. In the basis for the square, every supported triple has exactly one index with $b=1$. If $v_i$ denotes the probability of this event on leg $i$, then $v_1+v_2+v_3=1$. The conditional entropy of $a$ given $b$ is at most $\log 2$. With $H_2(v)=H(v,1-v)$, concavity gives
\[
 \frac13\sum_{i=1}^3 H(P_i)
 \le \log 2+\frac13\sum_{i=1}^3 H_2(v_i)
 \le \log 2+H_2(1/3).
\]
Consequently $\zeta_K^\theta(T\bx T)\le 2\exp(H_2(1/3))<4$. The filtration cover above has cost $3$ on the square, compared with cost $2$ on a single copy.

\section*{Acknowledgments}
The author directed the research. OpenAI Codex was used extensively in the development and checking of the arguments and in the writing of this manuscript.

\end{document}